\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Partitioning transitive tournaments of odd order into three shifted copies of a digraph}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}{Conjecture}

\newcommand{\word}[1]{\texttt{#1}}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\dF}{\vec F}

\title[Transitive tournaments of odd order in three shifted copies]{Partitioning transitive tournaments of odd order\\ into three shifted copies of a digraph}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $\sigma_n$ be the shift $x\mapsto x+1$ modulo $n$ on the vertices $0,1,\dots,n-1$ of the complete graph $K_n$, and
partition the edges of $K_n$ into three graphs $F_0,F_1,F_2$ such that $\sigma_n$ maps $F_0$ to $F_1$ and $F_1$ to $F_2$. Sali,
Simonyi and Tardos asked when the edges can be directed so that a transitive tournament arises and $\sigma_n$ still maps $F_0$
to $F_1$ and $F_1$ to $F_2$ as directed graphs. For even $n$ many partitions have this property. For odd $n$ a computer search
gave no example, and they conjectured that there is none, neither for three parts nor for any other number of parts. We show
that both conjectures are false. For every odd multiple $n\ge141$ of $3$ we give a partition into three parts, written as a word
with $(n-3)/2$ letters, and a linear order of the vertices, written as a word with $n$ letters, that directs the edges in the
desired way. The proof can be checked by hand: four words that are read off the order have to be beginnings of the first word,
and a table with $14$ more edges is the same for all $n$ up to shifts. For three parts and odd $n\le81$ a search with a SAT solver
found no example. For five parts the question is open.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{The question}

Let $K_n$ be the complete graph with the vertices $0,1,\dots,n-1$, which we read modulo $n$. Let $\sigma_n$ be the shift
$x\mapsto x+1$. It acts on vertices, on edges and on directed edges. A \emph{$\sigma_n$-partition} is a partition of the edge set
of $K_n$ into three graphs $F_0,F_1,F_2$ with
\[
  \sigma_n(F_0)=F_1\quad\text{and}\quad\sigma_n(F_1)=F_2 .
\]
Then also $\sigma_n(F_2)=F_0$. Such partitions exist if and only if $n$ is a multiple of $3$.

Now give every edge of $K_n$ a direction. The result is a \emph{transitive tournament} if there is a linear order of the
vertices such that every edge points to the vertex that comes later. We write $\dF_j$ for the graph $F_j$ with these
directions. Sali, Simonyi and Tardos \cite{SST} call a transitive tournament on the vertices of $K_n$ a \emph{transitive
$\sigma_n$-orientation} of the partition if
\begin{equation}\label{eq:def}
  \sigma_n(\dF_0)=\dF_1\quad\text{and}\quad\sigma_n(\dF_1)=\dF_2 .
\end{equation}
So the tournament consists of a directed graph and two shifted copies of it. Nothing is required for the image of $\dF_2$. If
the shift respected the directions of all edges, then $0,1,\dots,n-1$ would be a directed cycle.

For any number $k>1$ of parts the definitions are similar. A $\sigma_n$-$k$-partition has parts $F_0,\dots,F_{k-1}$ with
$\sigma_n(F_j)=F_{j+1}$ for $0\le j<k-1$, and in a transitive $\sigma_n$-orientation $\sigma_n(\dF_j)=\dF_{j+1}$ for the same
numbers $j$.

Figure~\ref{fig:six} shows an example with $n=6$ from \cite[Figure 1]{SST}. For $n=3$ there is none: each part is a
single edge, and by \eqref{eq:def} the three edges would form a directed cycle.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth]
\foreach \s in {0,1,2} {
  \begin{scope}[xshift=\s*4.7cm]
    \foreach \v in {0,...,5} \node[circle,draw,inner sep=2pt] (n\s\v) at ({90-60*\v}:1.45) {$\v$};
    \node at (0,-2.15) {$\dF_\s$};
  \end{scope}
}
\foreach \a/\b in {0/1,0/2,0/3,4/3,5/3} \draw[->] (n0\a) -- (n0\b);
\foreach \a/\b in {1/2,1/3,1/4,5/4,0/4} \draw[->] (n1\a) -- (n1\b);
\foreach \a/\b in {2/3,2/4,2/5,0/5,1/5} \draw[->] (n2\a) -- (n2\b);
\end{tikzpicture}
\caption{The transitive tournament with the order $0,1,2,5,4,3$ of its vertices, divided into three parts. A turn of the circle by one place
takes the first picture to the second one and the second one to the third one, with all directions. The next turn takes the third
picture to the first one with all directions reversed.}
\label{fig:six}
\end{figure}

\subsection*{What was known}

For two parts every partition has a transitive $\sigma_n$-orientation. This is part of a theorem on self-complementary graphs by
Sali and Simonyi \cite{SaSi}, for which Gy\'arf\'as \cite{Gy} gave a short proof.

For three parts this is not so. A $\sigma_n$-partition is determined by its \emph{defining sequence} $a_1,a_2,\dots$, where $a_t$
is the index of the part that contains the edge $\{0,t\}$, for $1\le t\le n/2$. The edge $\{x,x+t\}$ then lies in the part whose
index is $x+a_t$ modulo $3$. The sequence \emph{jumps} at $t$ if $a_{t+1}$ is neither $a_t$ nor $a_t+1$ modulo $3$. If $n$ is
even and the defining sequence never jumps, then there is a transitive $\sigma_n$-orientation \cite[Theorem 2]{SST}. In
particular, for every even multiple $n$ of $3$ some partition has one. The orders that are used for this go up and down only once
on the cycle $0,1,\dots,n-1$: they have one local minimum and one local maximum there. For odd $n$ no order of this kind
works \cite[Proposition 2]{SST}. The paper \cite{SST} also contains a blow-up construction, examples with more complicated orders,
and necessary conditions. All its examples have even $n$. A computer search for odd $n$ found nothing, and the paper ends with two
conjectures.

\begin{conjecture}[Sali, Simonyi and Tardos \cite{SST}]\label{conj:three}
If $n$ is odd, then no $\sigma_n$-partition has a transitive $\sigma_n$-orientation.
\end{conjecture}

\begin{conjecture}[Sali, Simonyi and Tardos \cite{SST}]\label{conj:all}
If $n$ is odd and $k>1$, then no $\sigma_n$-$k$-partition has a transitive $\sigma_n$-orientation.
\end{conjecture}

We found no later work on these conjectures.

\subsection*{The result}

\begin{theorem}\label{thm:main}
For every odd multiple $n\ge141$ of $3$ there is a $\sigma_n$-partition that has a transitive $\sigma_n$-orientation.
\end{theorem}

So both conjectures are false, the second one for $k=3$. The partitions and the orders are written down in
Section~\ref{sec:order}, and Section~\ref{sec:proof} has a proof that can be checked by hand. The orders have two local minima
and two local maxima on the cycle $0,1,\dots,n-1$. By the result for one local maximum that was just quoted, this is the
smallest possible number for odd $n$. The defining sequences do not jump.

For three parts and $n=3$ or $n=9$ there is no transitive $\sigma_n$-orientation \cite[Proposition 3]{SST}. For the odd
multiples of $3$ from $15$ to $81$ a search by computer found none (Section~\ref{sec:remarks}). We do not know the answer for those
from $87$ to $135$. Conjecture~\ref{conj:all} remains open for every odd number $k\ge5$ of parts.

\section{Edges that the shift reverses}

From now on $n$ is an odd multiple of $3$, and $N=(n-1)/2$. Every edge of $K_n$ can be written in exactly one way as $\{x,x+t\}$
with a vertex $x$ and $1\le t\le N$. We call $t$ the \emph{distance} of the edge.

Let $w$ be a word with $N-1$ letters, each of them \word{L} or \word{R}. For $1\le t\le N$ let $L(t)$ be the number of letters
\word{L} among the first $t-1$ letters of $w$. We define three graphs $F_0,F_1,F_2$ by
\begin{equation}\label{eq:parts}
  \{x,x+t\}\in F_j\quad\text{if}\quad j\equiv x+L(t)\pmod3 ,\qquad 1\le t\le N .
\end{equation}
This makes sense for vertices modulo $n$, because $n$ is a multiple of $3$. The three graphs form a $\sigma_n$-partition with the
defining sequence $L(1),L(2),\dots,L(N)$ modulo $3$. The sequence begins with $0$, it goes up by one at every letter \word{L}
and does not change at a letter \word{R}. So it never jumps.

Now fix a linear order of the vertices, and let every edge point to its later vertex. We say that the shift \emph{reverses} the edge
$\{x,y\}$ if $x$ comes before $y$ and $y+1$ comes before $x+1$, or if $y$ comes before $x$ and $x+1$ comes before $y+1$. Condition
\eqref{eq:def} says that no edge of $F_0$ or $F_1$ is reversed. By \eqref{eq:parts} this means the following.

\begin{lemma}\label{lem:class}
The order gives a transitive $\sigma_n$-orientation of the partition \eqref{eq:parts} if and only if every reversed edge
$\{x,x+t\}$ with $1\le t\le N$ satisfies
\begin{equation}\label{eq:class}
  x+L(t)\equiv2\pmod3 .
\end{equation}
\end{lemma}

Let the \emph{height} $h(x)$ of a vertex $x$ be the number of vertices that come before it. The \emph{step} $x$ is the pair
$(x,x+1)$. It goes \emph{up} if $h(x)<h(x+1)$, and otherwise it goes \emph{down}. Let $I(x)$ be the open interval between the numbers
$h(x)$ and $h(x+1)$.

\begin{lemma}\label{lem:steps}
Let $x$ and $y$ be different vertices. If one of the steps $x$ and $y$ goes up and the other one down, then the edge $\{x,y\}$ is
reversed if and only if $I(x)$ and $I(y)$ intersect. If both steps go up or both go down, then $\{x,y\}$ is reversed if and only if
one of the intervals $I(x)$ and $I(y)$ contains the other one.
\end{lemma}

\begin{proof}
First let the step $x$ go up and the step $y$ go down. If $h(x)>h(y)$, then $h(x+1)>h(x)>h(y)>h(y+1)$. In this case the edge is
not reversed, and $I(y)$ lies below $I(x)$. If $h(x)<h(y)$, then the edge is reversed if and only if $h(y+1)<h(x+1)$. As
$h(x)<h(y)$, this is exactly the condition for the intervals from $h(x)$ to $h(x+1)$ and from $h(y+1)$ to $h(y)$ to intersect.

Now let both steps go up, and let $h(x)<h(y)$. The edge is reversed if and only if $h(y+1)<h(x+1)$, and this means that $I(x)$ contains
$I(y)$. The interval $I(y)$ cannot contain $I(x)$. If both steps go down, turn the order upside down.
\end{proof}

\section{The partition and the order}\label{sec:order}

Let $i\ge0$ be an integer and $n=141+6i$. These are all odd multiples of $3$ from $141$ on, and $N=70+3i$. We write words in groups
of five letters. The spaces only make counting easier. An exponent means that a letter is repeated.

\subsection*{The partition}
We use the partition \eqref{eq:parts} for the word $w=V\,\word{R}^{3i}\,W$ with
\begin{align*}
  V&=\word{RLLRR LLRRR LLRLR LRRRR RLRLL RRRLL RRLLL},\\
  W&=\word{RLLRL LLRLL LLLLR LRLLL LRRLL RRLRR LRRL}.
\end{align*}
They have $35$ and $34$ letters. So $w$ has $69+3i=N-1$ letters, as it should. For $n=141$ the defining sequence is
\begin{center}
\word{00122 20111 12001 12222 22001 22220 11120}\\
\word{11200 12001 20120 01120 12220 11122 20001}.
\end{center}

\subsection*{The order}
The four \emph{turning points}
\[
  0,\qquad P=33+3i,\qquad Q=48+3i,\qquad T=84+3i
\]
are multiples of $3$. They cut the cycle $0,1,\dots,n-1$ into four arcs, and the heights will go up or down on a whole arc:

\begin{center}
\begin{tabular}{cllc}
\toprule
arc & from, to & heights & number of vertices strictly inside\\
\midrule
$A$ & from $0$ to $P$ & go up & $32+3i$\\
$B$ & from $P$ to $Q$ & go down & $14$\\
$C$ & from $Q$ to $T$ & go up & $35$\\
$D$ & from $T$ to $n=0$ & go down & $56+3i$\\
\bottomrule
\end{tabular}
\end{center}

To describe such an order it is enough to say for every place on which arc the vertex at this place lies. We do this with a word $S$
of $n$ letters. The letters \word{0}, \word{P}, \word{Q}, \word{T} stand for the turning points, and a letter \word{A}, \word{B},
\word{C} or \word{D} stands for a vertex strictly inside the arc. From the first place to the last one, the letters \word{A} are the
vertices $1,2,3,\dots$, the letters \word{B} are $Q-1,Q-2,\dots$, the letters \word{C} are $Q+1,Q+2,\dots$, and the letters \word{D}
are $n-1,n-2,\dots$. The word is
\[
  S=\word{0}\;X\;\word{A}^{3i}\;Y\;\word{Q}\;Z\;\word{P}\;\word{D}^{3i}\;U\;\word{T}
\]
with
\begin{align*}
  X&=\word{ADDAA DDAAA DDADA DAAAA ADADD AAADD AADDD},\\
  Y&=\word{ADDAD DDADD DDDD},\\
  Z&=\word{ADCBA DBDCC BDBDC CCBBA CBADC BDCAC ACCCB CBDBA CACCD BBACA CBD},\\
  U&=\word{CCCDD CCDDD CCDCD DDDDC DCDCC DDDCC DDCCD}.
\end{align*}
These words have $35$, $14$, $53$ and $35$ letters. The letter \word{A} occurs $19$ times in $X$, $3$ times in $Y$ and $10$ times in
$Z$. The letter \word{B} occurs $14$ times in $Z$. The letter \word{C} occurs $19$ times in $Z$ and $16$ times in $U$, and \word{D}
occurs $16$, $11$, $10$ and $19$ times in $X$, $Y$, $Z$ and $U$. This agrees with the numbers in the table above, and the length of $S$
is $n$. All letters \word{A} and \word{B} stand before \word{P}, and all letters \word{B} and \word{C} stand after \word{Q}. So the
heights really go up and down as in the table.

For $n=141$ the order begins with $0,1,140,139,2,3,138,137,4,5,6,136,\dots$, and the part from $Q$ to $P$ is
\begin{equation}\label{eq:middle}
\begin{gathered}
  48,\quad 23, 113, 49, 47, 24,\quad 112, 46, 111, 50, 51,\quad 45, 110, 44, 109, 52,\\
  53, 54, 43, 42, 25,\quad 55, 41, 26, 108, 56,\quad 40, 107, 57, 27, 58,\\
  28, 59, 60, 61, 39,\quad 62, 38, 106, 37, 29,\quad 63, 30, 64, 65, 105,\\
  36, 35, 31, 66, 32,\quad 67, 34, 104,\quad 33 .
\end{gathered}
\end{equation}
The whole order for $n=141$ is in the ancillary file \file{order.json}. Figure~\ref{fig:heights} shows its heights.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.09cm,y=0.037cm]
\draw (0,-7) -- (141,-7);
\foreach \x/\name in {0/0,33/P,48/Q,84/T,141/n} { \draw (\x,-7) -- (\x,-11); \node[below] at (\x,-11) {$\name$}; }
\draw[densely dotted] (0,50) -- (141,50);
\draw[densely dotted] (0,104) -- (141,104);
\node[right] at (141,50) {$h(Q)=50$};
\node[right] at (141,104) {$h(P)=104$};
\draw[very thin] plot[mark=*,mark size=0.55pt] coordinates {
(0,0) (1,1) (2,4) (3,5) (4,8) (5,9) (6,10) (7,13) (8,15) (9,17) (10,18) (11,19) (12,20) (13,21) (14,23) (15,26)
(16,27) (17,28) (18,31) (19,32) (20,36) (21,39) (22,43) (23,51) (24,55) (25,70) (26,73) (27,79) (28,81) (29,90)
(30,92) (31,98) (32,100) (33,104) (34,102) (35,97) (36,96) (37,89) (38,87) (39,85) (40,76) (41,72) (42,69) (43,68)
(44,63) (45,61) (46,57) (47,54) (48,50) (49,53) (50,59) (51,60) (52,65) (53,66) (54,67) (55,71) (56,75) (57,78)
(58,80) (59,82) (60,83) (61,84) (62,86) (63,91) (64,93) (65,94) (66,99) (67,101) (68,105) (69,106) (70,107)
(71,110) (72,111) (73,115) (74,116) (75,118) (76,124) (77,126) (78,128) (79,129) (80,133) (81,134) (82,137)
(83,138) (84,140) (85,139) (86,136) (87,135) (88,132) (89,131) (90,130) (91,127) (92,125) (93,123) (94,122)
(95,121) (96,120) (97,119) (98,117) (99,114) (100,113) (101,112) (102,109) (103,108) (104,103) (105,95) (106,88)
(107,77) (108,74) (109,64) (110,62) (111,58) (112,56) (113,52) (114,49) (115,48) (116,47) (117,46) (118,45)
(119,44) (120,42) (121,41) (122,40) (123,38) (124,37) (125,35) (126,34) (127,33) (128,30) (129,29) (130,25)
(131,24) (132,22) (133,16) (134,14) (135,12) (136,11) (137,7) (138,6) (139,3) (140,2) (141,0)};
\node at (12,36) {$A$};
\node at (43,82) {$B$};
\node at (60,97) {$C$};
\node at (122,58) {$D$};
\end{tikzpicture}
\caption{The heights of the vertices for $n=141$. All four arcs pass through the heights between the dotted lines.}
\label{fig:heights}
\end{figure}

\begin{theorem}\label{thm:explicit}
Let $i\ge0$ and $n=141+6i$. The order $S$ gives a transitive $\sigma_n$-orientation of the $\sigma_n$-partition \eqref{eq:parts} for
the word $w=V\,\word{R}^{3i}\,W$.
\end{theorem}

This contains Theorem~\ref{thm:main}.

\section{Proof}\label{sec:proof}

By Lemma~\ref{lem:class} we have to find all reversed edges and to show that they satisfy \eqref{eq:class}. From now on the two
turning points at the ends of an arc belong to the arc.

\subsection*{One step goes up and the other one down}

Let $\{x,y\}$ be a reversed edge such that one of the steps $x$ and $y$ goes up and the other one down. By Lemma~\ref{lem:steps} the
intervals $I(x)$ and $I(y)$ intersect. Choose a number $\ell$ in both of them that is not an integer. One of the steps lies on $A$ or
$C$, and the other one on $B$ or $D$. The arcs $A$ and $B$ meet at $P$, the arcs $B$ and $C$ at $Q$, the arcs $C$ and $D$ at $T$, and
the arcs $D$ and $A$ at $0$. So in each case the arcs of the two steps meet at one turning point $e$. The \emph{left} arc contains the
vertices $e-1,e-2,\dots$, and the \emph{right} arc contains $e+1,e+2,\dots$. On both arcs the heights move away from $h(e)$ in the same
direction until they pass the level $\ell$. Let $p$ vertices of the left arc and $q$ vertices of the right arc have heights strictly
between $h(e)$ and $\ell$. These vertices are $e-1,\dots,e-p$ and $e+1,\dots,e+q$. So the steps that pass the level $\ell$ are $e-p-1$ and
$e+q$, and our edge is $\{x,x+t\}$ with
\begin{equation}\label{eq:pair}
  x=e-p-1,\qquad t=p+q+1 .
\end{equation}

We define a word $w_e$ as follows. List the vertices of the two arcs in the order of the distance of their heights from $h(e)$, without
$e$ itself, and stop before the other end of one of the arcs is reached. Write \word{L} for a vertex of the left arc and \word{R} for a
vertex of the right arc. The first $p+q=t-1$ letters of $w_e$ belong to the vertices with heights between $h(e)$ and $\ell$, and $p$ of
them are \word{L}.

We claim that $w_0$, $w_P$, $w_Q$ and $w_T$ are beginnings of $w$. Then $t-1\le N-1$, so $t\le N$, and
$p=L(t)$. Since $e$ is a multiple of $3$, we get $x+L(t)=e-1\equiv2\pmod3$, which is \eqref{eq:class}.

To prove the claim we read the four words off $S$ and skip the letters that do not belong to the two arcs.
\begin{itemize}
\item For $e=0$ the two arcs are $D$ (left) and $A$ (right). We read $S$ from \word{0} forward to \word{P}, with \word{D} as
\word{L} and \word{A} as \word{R}. The letters are $X\,\word{A}^{3i}\,Y$ and then
\[
  \word{ADADD DDAAD DAADA ADAAD}
\]
from $Z$. The word $X$ turns into $V$, and $Y$ together with these $20$ letters turns into $W$. So $w_0=w$.
\item For $e=P$ the arcs are $A$ (left) and $B$ (right). We read $Z$ backward, with \word{A} as \word{L} and \word{B} as \word{R}. The
letters
\[
  \word{BAABB AABBB AABAB ABBBB BABA}
\]
turn into the first $24$ letters of $V$.
\item For $e=Q$ the arcs are $B$ (left) and $C$ (right). We read $Z$ forward, with \word{B} as \word{L} and \word{C} as \word{R}. The
letters
\[
  \word{CBBCC BBCCC BBCBC BCCCC CBCBB CCCBB CCB}
\]
turn into the first $33$ letters of $V$.
\item For $e=T$ the arcs are $C$ (left) and $D$ (right). We read $S$ from \word{T} backward to \word{Q}, with \word{C} as \word{L} and
\word{D} as \word{R}. The word $U$, read backward, is
\[
  \word{DCCDD CCDDD CCDCD CDDDD DCDCC DDDCC DDCCC}
\]
and turns into $V$. Then $\word{D}^{3i}$ turns into $\word{R}^{3i}$. The letters
\[
  \word{DCCDC CCDCC CCCCD CDCCC CDDCC DDCD}
\]
from $Z$ turn into the first $29$ letters of $W$.
\end{itemize}
This proves the claim.

\subsection*{Both steps go up or both go down}

Two steps on the same arc have disjoint intervals and give no reversed edge. So by Lemma~\ref{lem:steps} it remains to look at pairs of
steps on $A$ and $C$ and on $B$ and $D$ for which one interval contains the other one. This means that two consecutive vertices of one
arc stand between two consecutive vertices of the other arc in the order. So if exactly $r\ge1$ vertices of one arc stand between two
consecutive vertices of the other arc, then we get $r-1$ reversed edges, and there are no others.

\emph{The arcs $A$ and $C$.} The arc $C$ begins at $Q$, and the arc $A$ ends at $P$. So we only have to look at the part of $S$ from
\word{Q} to \word{P}. Without the letters \word{B} and \word{D} it is
\[
  \word{Q}\ \word{A}\ \word{C}\ \word{A}\ \word{CCCCC}\ \word{A}\ \word{C}\ \word{A}\ \word{CC}\ \word{A}\ \word{C}\ \word{A}\ \word{CCCC}\
  \word{A}\ \word{C}\ \word{A}\ \word{CC}\ \word{A}\ \word{C}\ \word{A}\ \word{C}\ \word{P} .
\]
Between two consecutive vertices of $C$ there is never more than one vertex of $A$. Between two consecutive vertices of $A$ there are
$5$, $2$, $4$ and $2$ vertices of $C$ in four cases, and at most one in all others. This gives $4+1+3+1=9$ reversed edges.

\emph{The arcs $B$ and $D$.} The end points of $B$ are $P$ and $Q$. So again we only have to look at the part of $S$ from \word{Q}
to \word{P}. Without the letters \word{A} and \word{C} it is
\[
  \word{Q}\ \word{D}\ \word{B}\ \word{D}\ \word{B}\ \word{D}\ \word{B}\ \word{D}\ \word{B}\ \word{D}\ \word{BBB}\ \word{D}\ \word{B}\ \word{D}\
  \word{BB}\ \word{D}\ \word{B}\ \word{D}\ \word{BBB}\ \word{D}\ \word{P} .
\]
Between two consecutive vertices of $B$ there is never more than one vertex of $D$. Between two consecutive vertices of $D$ there are
$3$, $2$ and $3$ vertices of $B$ in three cases, and at most one in all others. This gives $2+1+2=5$ reversed edges.

For $n=141$ the numbers of these vertices can be read from \eqref{eq:middle}. For example, the vertices $50,51,52,53,54$ of $C$ stand
between $24$ and $25$, and this gives the edges $\{24,50\}$, $\{24,51\}$, $\{24,52\}$ and $\{24,53\}$. Table~\ref{tab:edges} lists all
$14$ edges $\{x,y\}$ with their distances $t=y-x$. The numbers $L(t)$ are found by counting letters in $w$, where $V$ contains $16$
letters \word{L}. All numbers in the last row leave the remainder $2$ when divided by $3$. So \eqref{eq:class} holds.

\begin{table}[ht]
\centering
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{l*{9}{r}@{\hspace{14pt}}*{5}{r}}
\toprule
& \multicolumn{9}{c}{$x$ on $A$, $y$ on $C$} & \multicolumn{5}{c}{$x$ on $B$, $y$ on $D$}\\
\midrule
$x$ & 24 & 24 & 24 & 24 & 26 & 28 & 28 & 28 & 30 & 42 & 41 & 38 & 35 & 34\\
$y$ & 50 & 51 & 52 & 53 & 56 & 59 & 60 & 61 & 64 & 108 & 108 & 106 & 104 & 104\\
$t$ & 26 & 27 & 28 & 29 & 30 & 31 & 32 & 33 & 34 & 66 & 67 & 68 & 69 & 70\\
$L(t)$ & 11 & 11 & 11 & 11 & 12 & 13 & 13 & 13 & 14 & 35 & 36 & 36 & 36 & 37\\
$x+L(t)$ & 35 & 35 & 35 & 35 & 38 & 41 & 41 & 41 & 44 & 77 & 77 & 74 & 71 & 71\\
\bottomrule
\end{tabular}
\caption{The $14$ reversed edges $\{x,y\}$ for $n=141$ whose two steps go in the same direction.}
\label{tab:edges}
\end{table}

For $n=141+6i$ there are $3i$ more letters \word{A} before \word{Q} and $3i$ more letters \word{D} after \word{P}. So the vertices of
$A$, $B$ and $C$ in \eqref{eq:middle} grow by $3i$, and those of $D$ grow by $6i$. In the first nine columns of the table $x$ and $y$
grow by $3i$, and $t$ does not change. As $t\le34$, the number $L(t)$ depends only on $V$ and does not change either. In the last five
columns $x$ grows by $3i$ and $y$ by $6i$, so $t$ grows by $3i$. We have $t\ge66$ for $n=141$, and the $3i$ new letters of $w$ stand
after the first $35$ letters. They are \word{R}, so again the number of letters \word{L} before the place in question does not change. In
all $14$ columns $x+L(t)$ grows by $3i$, and $t\le70+3i=N$. So \eqref{eq:class} still holds, and the proof is complete.
\qed

\section{Remarks}\label{sec:remarks}

\subsection*{Where odd numbers make a difference}
The following argument, which is another form of the proof of \cite[Proposition 2]{SST}, shows why one local maximum is not enough for
odd $n$. Let $n=2N+1$ be a multiple of $3$, and suppose that an order gives a transitive $\sigma_n$-orientation of a
$\sigma_n$-partition. All reversed edges lie in $F_2$. So for every $t$ with $1\le t\le N$ the reversed edges $\{x,x+t\}$ have all their
$x$ in one class modulo $3$. Suppose that the heights have only one local minimum $e$ and only one local maximum on the cycle. Then
\eqref{eq:pair} gives a reversed edge $\{x_t,x_t+t\}$ for every $t$ from $1$ to $n-1$, and $x_{t+1}$ is $x_t$ or $x_t-1$. For $t=N+1$ we
can write this edge the other way around: it is $\{y,y+N\}$ with $y=x_{N+1}+N+1$. So $y$ and $x_N$ are in the same class modulo $3$, and
$N+1$ is $0$ or $1$ modulo $3$. But $2N+1\equiv0$ means that $N+1\equiv2$.

In the orders of Section~\ref{sec:order} no pair of arcs that meet at a turning point gets from the distance $N$ to the distance $N+1$,
because one of the two arcs always ends before that. The price is that between the heights of $Q$ and $P$ two arcs go up and two go
down, and the edges for two steps in the same direction have to fit as well. There are only $14$ of them, because in $Z$ the
letters \word{A} and \word{C} alternate most of the time, and so do the letters \word{B} and \word{D}.

\subsection*{How the orders were found}
They were found by computer. For given turning points the statements that $x$ comes before $y$, for all pairs of vertices, and that the
reversed edges $\{x,x+t\}$ have $x$ in a given class modulo $3$, for all $t$, are the variables of a propositional formula, and a SAT
solver looks for a solution. We used CaDiCaL 3.0.0, a later version of the solver described in \cite{Bi}. The first solution had $n=243$
and arcs with $60$, $24$, $60$ and $99$ steps. Shorter arcs then led to $n=141$ with $33$, $15$, $36$ and $57$ steps. This is the
smallest example that we found, and we do not claim that it is the smallest one. After that we noticed that three more letters \word{A}
before \word{Q} and three more letters \word{D} after \word{P} can be put in together, and this gave the infinite family.

\subsection*{Small odd numbers}
For $n=3$ and $n=9$ it is proved in \cite{SST} that there is no transitive $\sigma_n$-orientation. For the odd multiples of $3$ from $15$
to $81$ we gave the same kind of formula to the solver, now without any assumption on the shape of the order, and the answer was that it
has no solution. For every $n\le75$ the formula was written by at least two programs that had been made separately, and for $n=81$ only
by one. The solver was always the same, and its answers were not checked by another program. For $n\le33$ a direct search
without a SAT solver gave the same result. So this is the outcome of a computation and not a proof. The program \file{small\_n.py} in
the ancillary files writes such a formula and runs the solver.

\subsection*{Programs}
The proof in Section~\ref{sec:proof} does not need a computer. Two programs in the ancillary files confirm the result. They need only
Python and share no code. The program \file{verify.py} builds the partition and the order from the words $w$ and $S$ and compares the sets
of directed edges in \eqref{eq:def}, for $n=141,147,153,159,201,321$. It also checks the four words and Table~\ref{tab:edges}. As a test it
accepts examples with $n=6$, $12$ and $24$ from \cite{SST}, and it refuses the partition for $n=141$ after a change of any letter of
$w$. The program \file{second\_check.py} starts from the list of the $141$ vertices and the defining sequence. It works with a table of
all pairs of vertices, finds the partition again from the order alone, and continues up to $n=501$ by putting in six vertices at a
time. If the vertices at any two neighboring places of the order for $n=141$ are exchanged, then it finds that no partition fits. It
also goes through all orders for $n=6,9,12,15$. For $n=6$ exactly four of the nine partitions with $\{0,1\}$ in $F_0$ have a transitive
$\sigma_n$-orientation, as stated in \cite{SST}, and for $n=9$ and $n=15$ there is none.

\section{Open questions}

What is the smallest odd $n$ for which some $\sigma_n$-partition has a transitive $\sigma_n$-orientation? By Theorem~\ref{thm:main} it is at
most $141$, and if the search in Section~\ref{sec:remarks} is right, it is at least $87$.

Is Conjecture~\ref{conj:all} true for any odd number $k\ge5$ of parts? This is open already for $k=5$.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.


\begin{thebibliography}{9}

\bibitem{Bi}
A. Biere, T. Faller, K. Fazekas, M. Fleury, N. Froleyks and F. Pollitt,
CaDiCaL 2.0,
in: \emph{Computer Aided Verification} (CAV 2024), Lecture Notes in Computer Science 14681, Springer, 2024, 133-152.
\url{https://doi.org/10.1007/978-3-031-65627-9_7}

\bibitem{Gy}
A. Gy\'arf\'as,
Transitive tournaments and self-complementary graphs,
\emph{J. Graph Theory} 38 (2001), 111-112.
\url{https://doi.org/10.1002/jgt.1027}

\bibitem{SaSi}
A. Sali and G. Simonyi,
Orientations of self-complementary graphs and the relation of Sperner and Shannon capacities,
\emph{European J. Combin.} 20 (1999), 93-99.
\url{https://doi.org/10.1006/eujc.1998.0256}

\bibitem{SST}
A. Sali, G. Simonyi and G. Tardos,
Partitioning transitive tournaments into isomorphic digraphs,
\emph{Order} 38 (2021), 211-228.
\url{https://doi.org/10.1007/s11083-020-09535-2}.
Numbers of statements refer to version 1 of the preprint, \url{https://arxiv.org/abs/1806.00729}.

\end{thebibliography}
\end{document}